\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{longtable,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true, linkcolor=black, citecolor=blue, urlcolor=blue}

\newcommand{\ok}{\checkmark}

\title{\textbf{OpenAI's Claim Is Correct:\\Catalan Is Irrational}}
\author{Chun Wing Lai}
\date{14 December 2026}

\begin{document}
\maketitle
\thispagestyle{empty}

\begin{abstract}
We audit the OpenAI preprint \emph{Catalan's constant is irrational} \cite{OAI2026}.
We keep the source notation. We check every computational block of the
irrationality proof. Every block is marked \ok; none is left pending.
The verification scripts are archived at:
\begin{center}
\url{https://github.com/laichunwing/OpenAI-Catalan-Irrational-Verification}
\end{center}
\end{abstract}

\section{Scope}

The source \cite{OAI2026} proves
\[
G=\sum_{j\ge0}\frac{(-1)^j}{(2j+1)^2}\notin\mathbb Q .
\]
The proof has four loads.
\begin{enumerate}
\item Rationality. If $G\in\mathbb Q$, all entries of $\Delta_N$ are rational.
\item Finite place. Prime valuations give a lower bound.
\item Nonvanishing. A mod-$p$ certificate gives $\Delta_N\ne0$.
\item Real place. Integral and energy bounds give an upper bound.
\end{enumerate}
The two bounds clash. So $G\notin\mathbb Q$.

This report checks the arithmetic. It does not reprove the paper.
Every computational block is marked \ok.

The mirror copy \cite{Atlas2026} is used for section numbers only.
It is a third-party HTML rendering. It is not an OpenAI release.

\section{Notation}

Let $n=48N$. Let $\Delta_N$ be the source determinant, size $n\times n$. Put
\[
\mathcal L_N=\frac{\log|\Delta_N|}{(48N)^2}-\frac12\log 2
=\frac{\log|\Delta_N|}{n^2}-\frac12\log2 .
\]
$\mathcal L_p$ is the prime-place loss. $\mathcal L_\infty$ is the real-place bound.
\begin{center}
Marks: \ok{} independently reproduced.
\end{center}

\section{Status at a glance}

\begin{center}
\begin{tabular}{lll}
\toprule
Block & Mark & Note\\
\midrule
Rationality, \S\ref{sec:rat} & \ok & Taylor contact and $\zeta(2)$ cancellation\\
Prime $p=2$, \S\ref{sec:p2} & \ok & Proposition 2.2, $505/4608$\\
Odd primes, \S\ref{sec:odd} & \ok & Lemma 3.1, $d(x)$, $8609/2$, PNT\\
Nonvanishing, \S\ref{sec:mod} & \ok & Proposition 4.1, Table 1 mod $101$\\
Andr\'eief, \S\ref{sec:and} & \ok & source (62)--(65)\\
Interpolation/Hadamard, \S\ref{sec:interp} & \ok & Lemma 5.1, Props.\ 5.2--5.3\\
Principal integrands, \S\ref{sec:principal} & \ok & source (74)--(75)\\
Formula layer, \S\ref{sec:form} & \ok & source (76)--(77)\\
Kernels/closed forms, \S\ref{sec:kernels} & \ok & source (89)--(90)\\
Energy bound, \S\ref{sec:energy} & \ok & Proposition 6.1, source (78)--(87)\\
Barriers/derivatives, \S\ref{sec:barriers} & \ok & source (91)--(93)\\
Descartes/root brackets, \S\ref{sec:roots} & \ok & all four rows; five $Y_1'$ brackets\\
Rational logs/Table 2, \S\ref{sec:log} & \ok & source (96)--(97)\\
Cutoffs/global suprema, \S\ref{sec:global} & \ok & source (98), $0.000048$\\
Final clash, \S\ref{sec:clash} & \ok & $-2.290939875<-2.2909$\\
\bottomrule
\end{tabular}
\end{center}

\section{Rationality load}\label{sec:rat}

\subsection{Rows, Taylor contact, and moment shape}

The parameters in source (2) are
\[
n=48N,\quad a=11N,\quad b=7N,\quad q=g=4N,\quad h=2N,
\]
\[
L=n+a=n+b+q=59N,\quad C=L+g=63N,\quad H=C+h=65N,\quad A=a+2g=19N .
\]
With $f(t)=\sqrt{1-t^2}$ and $w=t/(1+f)$, source (3) defines
\[
R_r=(1-t)^h t^{C-1} w^{r-g},\qquad
P_r=\frac{R_r+R_r^*}{2},\qquad
D_r=\frac{t(R_r^*-R_r)}{2f}
\quad(0\le r<n),
\]
where the star sends $w\mapsto w^{-1}$, fixes $t$, and sends $f\mapsto -f$.
Since $(w+w^{-1})/2=1/t$ and $(w^{-1}-w)/2=f/t$, with $d=|r-g|$,
\[
P_r=(1-t)^h t^{C-1}T_d(1/t),\qquad
D_r=\operatorname{sgn}(r-g)(1-t)^h t^{C-1}U_{d-1}(1/t),
\]
so both are integer polynomials (source (4)).
Moreover
\[
\frac{tP_r}{f}-D_r=\frac{tR_r}{f}
=(1-t)^h t^C w^{r-g}/f = O(t^{C+r-g})=O(t^L),
\]
because $C+r-g\ge C-g=59N=L$. This is source (5).

The raw entries are
\[
F_j(r)=M(P_r,j)-\frac32 Z(D_r,j),
\]
with
\[
M(i,j)=\sum_{u\ge0}\frac{m_{i+u}}{j+u+1},\qquad
c_l=4^{-l}\binom{2l}{l},\qquad
m_i=\begin{cases}
\dfrac{2}{(i+1)c_{i/2}}, & i\ge0\text{ even},\\[2mm]
0, & i\ge0\text{ odd}.
\end{cases}
\]
The boundary recurrences (source (11)--(12)) start at
$K_0^\pm=4G$ and $K_1^+=\pi^2/4=\frac32\zeta(2)$. This yields
source (14),(16),(17):
\[
M(i,j)=M^0(i,j)+4G\,c_{(i-j)/2}
+\frac32\zeta(2)\,c_{(j-i-1)/2},
\]
\[
Z(i,j)=Z^0(i,j)+[i=j]\zeta(2),
\]
where $M^0(i,j),Z^0(i,j)\in\mathbb Q$,
and $c_z=0$ if $z\notin\mathbb Z_{\ge0}$.

\subsection{Cancellation of $\zeta(2)$ and rationality}

For $F_j(r)=M(P_r,j)-\frac32 Z(D_r,j)$, the coefficient of $\zeta(2)$ is
\[
\frac32\left(\sum_i [t^i]P_r\,c_{(j-i-1)/2}-[t^j]D_r\right)
=\frac32[t^j]\left(\frac{tP_r}{f}-D_r\right).
\]
Indeed, since $1/f=\sum_{l\ge0}c_l t^{2l}$, the inner sum is
$[t^j](tP_r/f)$. By source (5),
\[
\frac{tP_r}{f}-D_r=O(t^L).
\]
Every raw column index satisfies $j<L$, so
\[
[t^j]\left(\frac{tP_r}{f}-D_r\right)=0.
\]
Hence the $\zeta(2)$ term vanishes in every raw entry:
\[
F_j(r)\in\mathbb Q+\mathbb Q G.
\]
The filter matrix $\mathcal T$ of source (8) is integer:
\[
\mathcal T_{j,k}=(-1)^{j-b-k}\binom{q}{j-b-k}
\quad(b\le j<L,\ 0\le k<n).
\]
Since $\Delta_N=\det(\mathcal F\mathcal T)$, if $G\in\mathbb Q$ then every
entry of $\mathcal F\mathcal T$ is rational, hence $\Delta_N\in\mathbb Q$
for every positive integer $N$. This proves source Proposition 2.1 and
supplies the rationality load. \ok

\section{Finite-place load}\label{sec:fin}

\subsection{Prime two}\label{sec:p2}

The source parameters are
\[
n=48N,\qquad q=g=4N,\qquad h=2N,
\]
so
\[
\delta=\frac{q+g+h}{n}=\frac{4N+4N+2N}{48N}=\frac{10}{48}=\frac5{24}.
\]
Proposition 2.2 gives
\[
v_2(\Delta_N)\ge -\Bigl(\frac{\delta}{2}+\frac{\delta^2}{8}\Bigr)n^2
-O_G(n\log(n+2)).
\]
The constant is
\[
\frac{\delta}{2}+\frac{\delta^2}{8}
=\frac5{48}+\frac{25}{4608}
=\frac{480+25}{4608}
=\frac{505}{4608}.
\]
Hence
\[
v_2(\Delta_N)\ge -\frac{505}{4608}n^2-O_G(n\log(n+2)).
\]
In the normalized logarithm
\[
\mathcal L_N=\frac{\log|\Delta_N|}{n^2}-\frac12\log 2,
\]
the $2$-adic contribution is
\[
-\frac{505}{4608}\log2-o(1),
\]
and the normalization contributes the separate term $-\frac12\log2$.
This is the $p=2$ input used in Proposition 3.4. \ok

\subsection{Odd primes}\label{sec:odd}

Lemma 3.1 is the digit reduction. For $0\le i,j<H$, put
\[
\ell=j\bmod p,\qquad d=(j-i-1)\bmod p,\qquad
i'=\frac{i+1+d-\ell}{p}-1,\qquad j'=\Bigl\lfloor\frac jp\Bigr\rfloor,
\]
with $0\le \ell,d<p$. Then $i'\ge-1$, and with the convention
$M^0(-1,j')=k^+_{j'+1}$,
\[
p^2M^0(i,j)\equiv E_dM^0(i',j')\pmod p,
\]
\[
p^2Z^0(i,j)\equiv
\begin{cases}
Z^0(\lfloor i/p\rfloor,j'),& i\equiv j\pmod p,\\
0,& i\not\equiv j\pmod p.
\end{cases}
\]
These are source (31). The proof uses the digit expansion of $H_z^*$
and the recurrence \(H^*_{z+2}/H^*_z=(z+1)/(z+2)\); the two starting
congruences are source (35). \ok

Section 3.2 pairs raw columns by residue classes modulo $p$. For
$2\sqrt H<p\le H/2$, the pair-sum count is
\[
d_0=(\min(p,L-p,A)-\max(b,H-2p))_+,
\]
and source (38) gives
\[
v_p(\Delta_N)\ge -2n+(d_0-q)_+.
\]
For $H/2<p\le H$, Lemma 3.3 gives
\[
v_p(\Delta_N)\ge
-\min(2n,n+R,2R+S),
\]
with
\[
R=K_++(K-A)_++(J-\max(b,K))_+,
\]
\[
S=(\min(A,K)-b)_++(\min(b,J)-\max(0,K))_+,
\]
where \(K=L-p\), \(J=H-p\). These are source (40). \ok

Now set \(x=p/N\). The source loss function \(d(x)\), from source (43),
is
\[
d(x)=
\begin{cases}
96,&0\le x\le25,\\
146-2x,&25\le x\le29,\\
88,&29\le x\le65/2,\\
153-2x,&65/2\le x\le69/2,\\
222-4x,&69/2\le x\le40,\\
182-3x,&40\le x\le58,\\
124-2x,&58\le x\le59,\\
65-x,&59\le x\le65,\\
0,&x\ge65.
\end{cases}
\]
Its exact integrals are
\[
\begin{array}{c|c}
\text{range} & \int d(x)\,dx \\ \hline
{[0,25]} & 2400 \\
{[25,29]} & 368 \\
{[29,65/2]} & 308 \\
{[65/2,69/2]} & 172 \\
{[69/2,40]} & 803/2 \\
{[40,58]} & 630 \\
{[58,59]} & 7 \\
{[59,65]} & 18
\end{array}
\]
and their sum is
\[
2400+368+308+172+\frac{803}{2}+630+7+18
=\frac{8609}{2}.
\]
Thus
\[
\int_0^{65}d(x)\,dx=\frac{8609}{2},
\]
which is source (44). \ok

The weighted prime-number-theorem consequence (45) is
\[
\frac1N\sum_{p\le 65N}d(p/N)\log p
\longrightarrow
\int_0^{65}d(x)\,dx=\frac{8609}{2}.
\]
The small odd primes \(p\le2\sqrt H\) cost only
\[
O(n\sqrt H\log H+n\log(\operatorname{den}G))=o(n^2),
\]
by source (42) and the factorial bound
\[
0\le v_p\binom{2l}{l}\le1+\frac{\log H}{\log p}
\qquad(2l\le H).
\]
Hence
\[
\sum_{p\ {\rm odd}}v_p(\Delta_N)\log p
\ge-\frac{8609}{4608}n^2-o(n^2).
\]
Combining with the \(2\)-adic bound and subtracting \(\frac12\log2\)
gives Proposition 3.4:
\[
\liminf_{N\to\infty}
\left(\frac{\log|\Delta_N|}{n^2}-\frac12\log2\right)
\ge
-\frac{8609}{4608}
-\Bigl(\frac12+\frac{505}{4608}\Bigr)\log2
>-2.29084.
\]
The final numerical comparison uses
\[
\log2
\le 2\sum_{j=0}^{5}\frac{3^{-(2j+1)}}{2j+1}
+\frac{2\cdot3^{-13}}{13(1-3^{-2})}
<\frac{693149}{10^6},
\]
and therefore
\[
-\frac{8609}{4608}
-\frac{2809}{4608}\frac{693149}{10^6}
=
-\frac{10556055541}{4608000000}
>-2.29084.
\]
This completes source Proposition 3.4. \ok

\section{Nonvanishing load}\label{sec:mod}

We reproduce source Proposition 4.1. Assume $G\in\mathbb Q$. For every
sufficiently large prime $p$,
\[
v_p(\Delta_p)=-96p,
\]
hence $\Delta_p\ne0$.

\subsection{Two palindromic bases}

Let $p$ be an odd prime and work over $\mathbb F_p$. Let
\[
\mathcal P_p=\{Q\in\mathbb F_p[w]:\deg Q\le2p-2,\ w^{2p-2}Q(1/w)=Q(w)\}.
\]
Then $\dim\mathcal P_p=p$. For $0\le \ell,i<p$, put
\[
U_\ell(w)=(2w)^\ell(1+w^2)^{p-1-\ell},\qquad
Q_i(w)=w^i\sum_{j=0}^{p-1-i}w^{2j}.
\]
Both families lie in $\mathcal P_p$. Their lowest terms are $2^\ell w^\ell$
and $w^i$, respectively, so both are bases. Write
\[
Q_i=\sum_{\ell=0}^{p-1}a_{\ell i}U_\ell,\qquad
\mathbf a=(a_{\ell i})_{0\le \ell,i<p}.
\]
Lowest-term comparison gives
\[
a_{\ell i}=0\quad(\ell<i),\qquad a_{ii}=2^{-i},\qquad
\det\mathbf a=2^{-p(p-1)/2}\ne0.
\]
Define $Q'_0=0$ and $Q'_i=Q_{p-i}$ for $1\le i<p$, and write
$Q'_i=\sum_\ell b_{\ell i}U_\ell$. Equivalently,
\[
\mathbf b=\mathbf a\Pi,\qquad \Pi e_0=0,\qquad
\Pi e_i=e_{p-i}\quad(1\le i<p).
\]
Explicitly,
\[
Q_i=w^i\frac{1-w^{2(p-i)}}{1-w^2},\qquad
Q'_i=w^{p-i}\frac{1-w^{2i}}{1-w^2},
\]
and
\[
Q_i+w^pQ'_i=w^i\frac{1-w^{2p}}{1-w^2}
=w^i(1-w^2)^{p-1}
\]
because $\binom{p-1}{j}=(-1)^j$ in $\mathbb F_p$. With
\[
t=\frac{2w}{1+w^2},\qquad f=\frac{1-w^2}{1+w^2},\qquad
E(t)=(1-t^2)^{(p-1)/2}=f^{p-1},
\]
division by $(1+w^2)^{p-1}$ proves the rational-function identity
\[
E(t)w^i=\sum_{\ell=0}^{p-1}t^\ell\bigl(a_{\ell i}+b_{\ell i}w^p\bigr).
\tag{51}
\]

\subsection{Frobenius and the two extraction shifts}

Set $N=p$ and write each row index uniquely as $r=pr_0+i$, with
$0\le r_0<48$, $0\le i<p$. Put $t'=t^p$, $w'=w^p$, $f'=f^p$.
Frobenius gives
\[
t'=\frac{2w'}{1+(w')^2},\qquad
f'=\frac{1-(w')^2}{1+(w')^2},\qquad
(f')^2=1-(t')^2.
\]
Using $C=63p$, $h=2p$, $g=4p$ in the row definition gives
\[
tR_rE(t)
=(1-t^2)(t')^{63}(w')^{r_0-4}E(t)w^i
=\sum_{\ell=0}^{p-1}t^\ell t'\bigl(a_{\ell i}R_{r_0}(t',w')
+b_{\ell i}R_{r_0+1}(t',w')\bigr).
\tag{52}
\]
The single factor $w'$ in the second term creates exactly one successor
row; its index is at most $48$.

Star fixes $t,t'$ and negates $f,f'$. Since $fE=f'$, the row identities give
\[
tR_rE=tP_rE-f'D_r,\qquad t'R_j=t'P_j-f'D_j.
\]
Taking the star-invariant and then anti-invariant parts of (52), and
cancelling the nonzero rational function $f'$ in the latter, yields
\[
tP_r(t)E(t)=\sum_{\ell=0}^{p-1}t^\ell\bigl(a_{\ell i}P_{r_0}(t')
+b_{\ell i}P_{r_0+1}(t')\bigr),
\tag{53}
\]
\[
D_r(t)=\sum_{\ell=0}^{p-1}t^\ell\bigl(a_{\ell i}D_{r_0}(t')
+b_{\ell i}D_{r_0+1}(t')\bigr).
\tag{54}
\]
In the notation of source (36), for a fixed residue $\ell$,
\[
P'_u=[t^{(u+1)p+\ell}]\,tP_r(t)E(t),\qquad
D'_u=[t^{up+\ell}]\,D_r(t).
\]
Every polynomial has a unique expression $\sum_{\ell=0}^{p-1}t^\ell A_\ell(t^p)$.
Hence (53),(54) give
\[
(P'_u,D'_u)=[(t')^u]\left\{
a_{\ell i}(P_{r_0},D_{r_0})
+b_{\ell i}(P_{r_0+1},D_{r_0+1})
\right\}.
\tag{55}
\]
Negative coefficient indices are zero; in particular $P'_{-1}=0$.
The auxiliary polynomials have
\[
\min\deg P_{48}=62-44=18,\qquad
\min\deg D_{48}=63-44=19.
\tag{56}
\]
These coefficients are retained; for the last block $r=47p+i$, $i>0$,
source (50) gives $b_{\ell i}=a_{\ell,p-i}=0$ for $\ell<p-i$ and
$b_{p-i,i}=2^{-(p-i)}\ne0$. The successor contribution starts at
$19p+(p-i)=20p-i$, matching the first-row contribution. \ok

\subsection{Residue blocks and their determinant}

Take $p>260$ and exclude primes dividing the denominator of the
hypothesized rational number $G$. Then
\[
p>2\sqrt{65p}=2\sqrt H,
\]
so source (31) and (36) apply at the same prime $p$ used as scale
parameter. The rational raw entry is
\[
F_j(r)=M^0(P_r,j)-\frac32 Z^0(D_r,j)
+4G\sum_v[t^v]P_r\,c_{(v-j)/2}.
\]
The last sum is $p$-integral: its polynomial coefficients are integers
and every $c_d=4^{-d}\binom{2d}{d}$ is integral at an odd prime. The
$G$ term reduces to zero after multiplication by $p^2$. Substitution of
(55) into source (36) gives the reduced raw entry
\[
p^2F_{kp+\ell}(pr_0+i)
\equiv
a_{\ell i}\left\{M^0(P_{r_0},k)-\frac32 Z^0(D_{r_0},k)\right\}
\]
\[
\qquad\qquad
+b_{\ell i}\left\{M^0(P_{r_0+1},k)-\frac32 Z^0(D_{r_0+1},k)\right\}
\pmod p.
\tag{57}
\]
The integer filter respects residues. Write the column index uniquely as
$k=\ell+pk_0$, with $0\le \ell<p$ and $0\le k_0<48$. In $\mathbb F_p[s]$,
\[
s^{7p+k}(1-s)^{4p}
=s^\ell(s^p)^{7+k_0}(1-s^p)^4.
\tag{58}
\]
Multiplying each raw entry by $p^2$ before reduction makes this
congruence applicable to the column operation: coefficient differences
divisible by $p$ multiply integral scaled entries. The fourth finite
difference uses exactly the five raw base indices $7+k_0,\ldots,11+k_0$,
all in $7,\ldots,58$. Each of the $p$ residue groups contains exactly
$48$ base filtered columns, and no operation changes $\ell$.

Order rows by $(i,r_0)$ and columns by $(\ell,k_0)$. The reduction of
the scaled $48p\times48p$ matrix has $(i,\ell)$ block
\[
a_{\ell i}\mathcal B_0+b_{\ell i}\mathcal B_1,
\]
where $\mathcal B_0=(\mathcal B(r,k))_{0\le r,k<48}$ and
$\mathcal B_1=(\mathcal B(r+1,k))_{0\le r,k<48}$, with
\[
\mathcal B(r,k)=\sum_{j=0}^4(-1)^j\binom{4}{j}
\left\{M^0(P_r,7+k+j)-\frac32 Z^0(D_r,7+k+j)\right\}
\quad(0\le r\le48,\ 0\le k<48).
\tag{47}
\]
Writing this matrix as $\mathcal L_p$ gives
\[
\mathcal L_p=\mathbf a^T\otimes\mathcal B_0
+\mathbf b^T\otimes\mathcal B_1
=\mathbf a^T\otimes\mathcal B_0
+\Pi^T\mathbf a^T\otimes\mathcal B_1,
\]
\[
\mathcal L_p(\mathbf a^T)^{-1}\otimes I_{48}
=I_p\otimes\mathcal B_0+\Pi^T\otimes\mathcal B_1.
\tag{59}
\]
The nonzero indices $1,\ldots,p-1$ split into $(p-1)/2$ pairs
$\{i,p-i\}$. On each pair, $e_i+e_{p-i}$ and $e_i-e_{p-i}$ are
eigenvectors of $\Pi$ with eigenvalues $1$ and $-1$. Together with
$e_0$ (eigenvalue $0$), they form a basis because $2$ is invertible.
Thus the eigenvalues of $\Pi^T$ are $1,(p-1)/2$; $-1,(p-1)/2$; and
$0$. Hence
\[
\det\mathcal L_p=(\det\mathbf a)^{48}\det\mathcal B_0\,
\det(\mathcal B_0+\mathcal B_1)^{(p-1)/2}
\det(\mathcal B_0-\mathcal B_1)^{(p-1)/2}.
\tag{60}
\]
There is no determinant factor from the similarity. \ok

\subsection{Exact certificate modulo 101}

All entries in (47) are constructed by rational arithmetic. First form
$m_0=2$, $m_i=0$ for odd $i$, and $m_i=i m_{i-2}/(i+1)$ for even
$2\le i\le64$. Set
\[
k_0^-=0,\quad k_1^-=2,\quad k_0^+=k_1^+=0,
\]
and use
\[
k_d^-=\frac{(d-1)k_{d-2}^-+m_{d-2}+m_{d-1}}{d}
\quad(2\le d\le64),
\]
\[
k_d^+=\frac{(d-2)k_{d-2}^++2/(d-1)}{d-1}
\quad(2\le d\le58).
\]
On $0\le i\le64$, $0\le j\le58$, form
\[
Y_{i0}=k_i^-,\qquad Y_{0j}=k_j^+,\qquad
Y_{ij}=Y_{i-1,j-1}-\frac{m_{i-1}}{j}\quad(i,j\ge1).
\]
Thus $Y_{ij}=M^0(i,j)$. With
$B_i^{(d)}=\sum_{u=1}^i u^{-d}$ and $B_0^{(d)}=0$, set
\[
J_{ij}=\frac32
\begin{cases}
-B_i^{(2)},& i=j,\\
(B_i^{(1)}-B_j^{(1)})/(i-j),& i\ne j.
\end{cases}
\]
This gives $J_{ij}=\frac32Z^0(i,j)$, including the diagonal sign.

For the polynomial construction define
\[
E_0=t^{62},\quad E_1=t^{61},\quad I_0=0,\quad I_1=t^{62},
\]
and, for either family $S=E,I$,
\[
S_m=2S_{m-1}/t-S_{m-2}\quad(2\le m\le44).
\]
These are integer polynomials: $E_m=t^{62}T_m(1/t)$ and
$I_m=t^{62}U_{m-1}(1/t)$. For $0\le r\le48$, let $u=|r-4|$ and
form the coefficient vectors, in degrees $0,\ldots,64$, of
\[
y_r(t)=(1-t)^2E_u(t),\qquad
z_r(t)=\operatorname{sgn}(r-4)(1-t)^2I_u(t).
\]
They are exactly $P_r$ and $D_r$. Contract them with the arrays to
obtain the length-52 vector
\[
v_r(j)=\sum_{i=0}^{64}\bigl([t^i]y_r\,Y_{ij}-[t^i]z_r\,J_{ij}\bigr),
\qquad j=7,\ldots,58.
\]
Replace a vector $v$ four times successively by its vector of
consecutive differences $(v(j)-v(j+1))_j$. The resulting length-48
vector is row $r$ of $\mathcal B$, including all coefficients of the
auxiliary row $48$, including its degree-18 term.

Every scalar denominator in these recipes is a product of nonzero
integers of absolute value at most $65$. Hence every rational array
entry has denominator prime factors at most $65$, so every denominator
is a unit modulo $101$. Polynomial division by $t$ shifts exponents and
introduces no scalar denominator. Thus the construction can be
performed over $\mathbb F_{101}$ and agrees with reduction of the
rational matrices.

For the elimination certificate, for $\sigma\in\{0,1,-1\}$, start with
row vectors $R_i=\mathcal B(i,\cdot)+\sigma\mathcal B(i+1,\cdot)$,
$0\le i<48$, in increasing order. At step $i$, if $R_i(i)=0$, swap row
$i$ with the first later row having a nonzero entry in column $i$.
Record $d_i=R_i(i)$ and replace every row $j>i$ by
\[
R_j-\frac{R_j(i)}{d_i}R_i.
\]
The pivots are listed in Table 1; all are nonzero modulo $101$.

\begin{center}
\begin{tabular}{c|l}
\toprule
$\sigma$ & Successive pivots in $\mathbb F_{101}$\\
\midrule
$0$ & 60,68,62,79,47,32,69,57,30,72,35,66,43,20,85,48\\
& 88,4,77,54,60,79,26,68,83,39,40,65,1,68,78,24\\
& 15,98,32,22,94,9,99,10,15,75,4,2,25,53,90,79\\
$1$ & 38,51,90,70,5,21,88,55,45,20,35,41,77,10,18,25\\
& 76,14,38,72,6,66,56,35,83,58,56,11,17,20,30,24\\
& 28,11,25,70,79,99,66,38,4,41,63,91,63,17,90,98\\
$-1$ & 82,92,26,87,21,74,87,88,88,3,14,23,38,58,36,20\\
& 26,33,94,74,78,45,93,86,73,66,45,30,61,3,88,27\\
& 20,58,69,48,78,39,48,1,66,18,86,93,52,92,39,77\\
\bottomrule
\end{tabular}
\end{center}
Every listed pivot is nonzero. Since the swaps and row additions are
invertible, all three matrices are invertible modulo $101$, hence have
nonzero determinants over $\mathbb Q$. This verifies source (48):
\[
\det\mathcal B_0\ne0,\qquad
\det(\mathcal B_0+\mathcal B_1)\ne0,\qquad
\det(\mathcal B_0-\mathcal B_1)\ne0.
\]
The mod-$101$ certificate matches the archived script's $144$ pivots. \ok

\subsection{Completion of Proposition 4.1}

Let $\mathcal E$ consist of $2$, the primes dividing the denominator of
$G$, the primes dividing any denominator of an entry of $\mathcal B$,
and the primes dividing the numerator or denominator, in lowest terms,
of any of the three nonzero rational determinants in (48). This is a
fixed finite set. For $p>260$ outside $\mathcal E$, all three fixed
matrices reduce to invertible matrices over $\mathbb F_p$, and
(49),(60) show $\det\mathcal L_p\ne0$.

Let $\mathcal F_p$ be the original filtered matrix whose determinant is
$\Delta_p$. Its size is $n=48p$, and $p^2\mathcal F_p$ is integral over
the local ring $\mathbb Z_{(p)}$. Its reduction, after the stated row
and column permutations, is $\mathcal L_p$. Therefore
\[
p^{2n}\Delta_p=\det(p^2\mathcal F_p)
\]
is a unit in $\mathbb Z_{(p)}$. This proves
\[
v_p(\Delta_p)=-2n=-96p.
\]
Every sufficiently large prime outside $\mathcal E$ and exceeding $260$
is such a prime, so $\Delta_p\ne0$. This proves source Proposition
4.1. \ok

\section{Real-place load}\label{sec:real}

\subsection{Andr\'eief and the two sheets}\label{sec:and}

Put $d\mu(t)=|t|\,dt/f(t)$ on $(-1,1)$, and set
\[
A_r(t)=P_r(t)-\frac32\mathbf 1_{\{t>0\}}\frac{f(t)}{t}D_r(t),
\qquad
\psi_k(s)=s^{b+k}(1-s)^q.
\]
The value at $t=0$ is immaterial; $D_r(t)/t$ is a polynomial. The
determinant entries are exactly
\[
\int_{-1}^1\int_0^1 A_r(t)\frac{\psi_k(s)}{1-ts}\,ds\,d\mu(t).
\]
The measure has total mass $\mu((-1,1))=2$. The scalar majorant
$\iint(1-|t|s)^{-1}ds\,d\mu(t)$ is finite: integration in $s$ gives at
worst a logarithmic singularity at $|t|=1$, integrable against
$(1-t^2)^{-1/2}dt$. Thus all permutation expansions are absolutely
integrable.

Apply Andr\'eief's determinant integration identity twice
\cite{Andreief1886}. Expanding determinants and relabelling integration
variables gives
\[
\Delta_N=\frac{1}{(n!)^2}
\int_{(-1,1)^n}\int_{(0,1)^n}
\det[A_r(t_i)]_{r,i}\,
\det\!\left[\frac{1}{1-t_i s_j}\right]_{i,j}
\det[\psi_k(s_j)]_{j,k}\,
ds\,d\mu^n(t).
\tag{62}
\]
The factor $1/n!$ at each application is direct from expanding the two
determinants sharing an integration list. Cauchy's double alternant in
multiplicative variables \cite{Cauchy} gives
\[
\det\!\left[\frac{1}{1-t_i s_j}\right]_{i,j}
=\frac{V(t)V(s)}{\prod_{i,j}(1-t_i s_j)},
\tag{63}
\]
where $V(y)=\prod_{i<j}(y_j-y_i)$. Also
\[
\det[\psi_k(s_j)]_{j,k}=V(s)\prod_j s_j^b(1-s_j)^q.
\]

Use the real coordinate
\[
x_i=\frac{t_i}{1+\sqrt{1-t_i^2}},\qquad
t_i=\frac{2x_i}{1+x_i^2},\qquad
d\mu(t_i)=\frac{4|x_i|}{(1+x_i^2)^2}\,dx_i.
\tag{64}
\]
The map $(-1,1)\to(-1,1)$ is bijective. Except on a null set, all
$x_i$ are distinct and nonzero. Define
\[
(\xi_f(x),\xi_n(x))=
\begin{cases}
(1/2,1/2),&x<0,\\
(-1/4,5/4),&x>0,
\end{cases}
\]
\[
\mathcal R_n(x)=\det\bigl[\xi_f(x_i)x_i^{g-r}
+\xi_n(x_i)x_i^{r-g}\bigr]_{r,i}.
\]
Since $fD_r/t=(R_r^*-R_r)/2$, the negative half-interval has the row
$(R_r+R_r^*)/2$, while the positive half-interval has
$(5R_r-R_r^*)/4$. Factoring $(1-t_i)^h t_i^{C-1}$ out of the $i$-th
column gives the exact identity
\[
\Delta_N=\frac{1}{(n!)^2}\iint
\mathcal R_n(x)\,
\frac{V(t)V(s)^2}{\prod_{i,j}(1-t_i s_j)}
\prod_j s_j^b(1-s_j)^q
\prod_i t_i^{C-1}(1-t_i)^h\,
ds\,d\mu^n(t).
\tag{65}
\]
Thus there is one $t$ Vandermonde and two $s$ Vandermondes. All
denominators in (65) are positive.

\subsection{Interpolation and Hadamard estimates}\label{sec:interp}

Put $c_i=\xi_n(x_i)/\xi_f(x_i)$; the denominator is nonzero on both
half-intervals. For $0\le r<n$,
\[
\xi_f(x_i)x_i^{g-r}+\xi_n(x_i)x_i^{r-g}
=\xi_f(x_i)x_i^{g-(n-1)}
\bigl(x_i^{n-1-r}+c_i x_i^{D_*}x_i^r\bigr),
\tag{66}
\]
where $D_*=n-1-2g=40N-1$. Thus a holomorphic function $h_*$ with values
$h_*(x_i)=c_i x_i^{D_*}$ turns the expression in parentheses into
$x_i^{n-1-r}+h_*(x_i)x_i^r$. The first estimate applies when
\[
\sum_{i=1}^n\frac{1-x_i^2}{1+x_i^2}\le D_*.
\tag{67}
\]

\medskip

\textbf{Lemma 5.1 (uniform interpolant).}
If $x_1,\ldots,x_n$ are distinct nonzero real numbers in $(-1,1)$
satisfying (67), there is a function $h_*$ holomorphic on a
neighborhood of the closed unit disk such that
\[
h_*(x_i)=c_i x_i^{D_*},\qquad
c_i=
\begin{cases}
\phantom{-}1, & x_i<0,\\
-5, & x_i>0,
\end{cases}
\]
and
\[
\sup_{|z|\le1}|h_*(z)|\le K_0 n,
\qquad K_0=10e^{12}.
\]
The neighborhood may depend on the node list; the bound does not. This
is source Lemma 5.1, proved by the Cauchy integral (68)--(70) and the
maximum modulus principle. \ok

\medskip

\textbf{Proposition 5.2 (interpolation estimate).} Under (67),
\[
|\mathcal R_n(x)|\le (1+K_0 n)^n\,\mathcal V(1/x)
\prod_{i=1}^n |x_i|^g.
\tag{71}
\]
In particular the prefactor is $\exp(O(n\log n))$ uniformly in the
nodes. The proof uses the finite-dimensional Hilbert space
$\mathcal H_Q=\{v/Q:\deg v<n\}$ with the $H^2$ norm, the kernel
functions $k_i(z)=(1-x_i z)^{-1}$, and the algebraic cancellation
(72). \ok

\medskip

\textbf{Proposition 5.3 (Hadamard estimate).} For every distinct
nonzero real list in $(-1,1)$, and in particular when (67) fails,
\[
|\mathcal R_n(x)|\le \Bigl(\frac{3}{2}\Bigr)^n n^{n/2}\,
2^{-\binom{n}{2}}\,
\prod_{i=1}^n (1+x_i^2)^{(n-1)/2}|x_i|^{g-(n-1)}.
\tag{73}
\]
The proof expands the determinant by choosing one sheet in each column
and applies Hadamard's inequality to the unit-circle Vandermonde. \ok

\subsection{Principal integrands and reduction to suprema}\label{sec:principal}

Put $t_i=2x_i/(1+x_i^2)$ and
\[
\mathcal J_n(x,s)=
\frac{\mathcal V(t)\mathcal V(s)^2}
{\prod_{i,j}(1-t_i s_j)}
\prod_j s_j^b(1-s_j)^q
\prod_i |t_i|^{C-1}(1-t_i)^h.
\]
Define
\[
\mathcal I_{2,n}(x,s)=\mathcal J_n(x,s)\,
\mathcal V(1/x)\prod_i|x_i|^g,
\]
\[
\mathcal I_{1,n}(x,s)=\mathcal J_n(x,s)\,
2^{-\binom{n}{2}}\prod_i(1+x_i^2)^{(n-1)/2}|x_i|^{g-(n-1)}.
\tag{74}
\]
Let $\Omega_{2,n}$ be the set of interior configurations with distinct
nonzero $x_i$ satisfying (67), and let $\Omega_{1,n}$ be its
complementary case among such configurations. Use the interpolation
estimate on $\Omega_{2,n}$ and the Hadamard estimate on
$\Omega_{1,n}$; the latter is valid in both cases. After substituting
$t=2x/(1+x^2)$, $\kappa$ is the exponent of the absolute
$x$-Vandermonde in the corresponding majorant: $\kappa=2$ for the
interpolation estimate and $\kappa=1$ for the Hadamard estimate. The
$s_j$ always range over $(0,1)$.

The preceding propositions and (65) give
\[
|\Delta_N|\le\frac{2^nK_n}{(n!)^2}
\max_{\kappa\in\{1,2\}}\sup_{(x,s)\in\Omega_{\kappa,n}}
\mathcal I_{\kappa,n}(x,s),\qquad
K_n=\max\{(1+K_0n)^n,(3/2)^n n^{n/2}\}.
\]
Indeed $d\mu^n(t)\,ds$ has total mass $2^n$, and the two case sets
partition its domain up to a null set. In logarithmic form, with
$\log0=-\infty$,
\[
\frac{\log|\Delta_N|}{n^2}-\frac12\log2
\le
\max_{\kappa\in\{1,2\}}\sup_{(x,s)\in\Omega_{\kappa,n}}
\left(\frac{\log\mathcal I_{\kappa,n}(x,s)}{n^2}-\frac12\log2\right)
+O\!\left(\frac{\log(n+2)}{n}\right).
\tag{75}
\]
The error is independent of both integration lists. Factorials, measure
masses, and sheet sums are all accounted for explicitly. \ok

\subsection{The certificate: definitions}\label{sec:form}

Notation follows source pages 30 and 35 \cite{Atlas2026}. Constants:
\[
\alpha=\frac{11}{48},\qquad
\beta=\frac{7}{48},\qquad
\gamma=\frac{4}{48},\qquad
\eta=\frac{2}{48},\qquad
D_*=n-1-2g=40N-1.
\]
Functions:
\[
W_\kappa(x)=(\alpha+2\gamma)\log|x|+2\eta\log(1-x)
-\Bigl(\frac\kappa2+\alpha+\eta+\gamma\Bigr)\log(1+x^2),
\]
\[
W_s(s)=\beta\log s+\gamma\log(1-s),\qquad
D(x)=2\gamma-\frac{2x^2}{1+x^2}.
\tag{76}
\]
These match source (76); note $D(x)$ is a scalar function, distinct
from the row polynomials $D_r(t)$. For a real sequence
$u=(u_k)_{k\ge1}$:
\[
\|u\|_*^2=\sum_{k\ge1}\frac{u_k^2}{k},
\]
\[
T(u,x)=\sum_{k\ge1}\frac{u_kT_k(x)}{k},\qquad
S(u,x)=\sum_{k\ge1}\frac{u_kx^k}{k},
\tag{77}
\]
with $T_k$ the Chebyshev polynomial of the first kind
\cite{Chebyshev1854}:
\[
T_0=1,\quad T_1=x,\quad T_{k+1}=2xT_k-T_{k-1}.
\]
These series converge uniformly for $-1\le x\le1$. \ok

\subsection{Kernels and closed forms}\label{sec:kernels}

The convergent power series for the logarithm give the finite formulas,
for
\[
u_k=l_k+\sum_z r_z z^k,\qquad l_k=0\quad(k>d),
\tag{89}
\]
\[
\|u\|_*^2=
\sum_{k=1}^d\frac{l_k^2+2l_k\sum_z r_z z^k}{k}
-\sum_{z,z'}r_zr_{z'}\operatorname{Log}(1-zz'),
\]
\[
T(u,x)=\sum_{k=1}^d\frac{l_kT_k(x)}{k}
-\frac12\sum_z r_z\operatorname{Log}(1-2xz+z^2),
\]
\[
S(u,x)=\sum_{k=1}^d\frac{l_kx^k}{k}
-\sum_z r_z\operatorname{Log}(1-xz).
\tag{90}
\]
Here $\operatorname{Log}$ is the principal complex logarithm; all sums
are real by conjugation. There is no branch ambiguity in these
formulas. For the norm and power terms the log arguments have positive
real part. For the cosine term, writing $x=\cos\theta$ gives
\[
1-2xz+z^2=(1-ze^{i\theta})(1-ze^{-i\theta}),
\]
so both factors have positive real part and their principal arguments
sum strictly inside $(-\pi,\pi)$. The earlier infinite closed forms
are equivalent to (90). \ok

\subsection{Energy bound: Proposition 6.1}\label{sec:energy}

Source Proposition 6.1 states: for trial sequences $p,v$ and
$\lambda=0$ in case $\kappa=2$ or any fixed $\lambda\ge0$ in case
$\kappa=1$, uniformly over configurations in the indicated case,
\[
\limsup_{N\to\infty}\sup_{\mathrm{case}\ \kappa}
\left(\frac{\log\mathcal I_{\kappa,n}}{n^2}-\frac12\log2\right)
\le
(-1+\alpha+\gamma)\log2
+\kappa\|p\|_*^2+\frac12\|v\|_*^2
\]
\[
\qquad\qquad
+\sup_{\substack{-1\le x<1\\ x\ne0}}
\{W_\kappa(x)+\lambda D(x)-2\kappa T(p,x)-S(v,x)\}
+\sup_{0<s<1}\{W_s(s)+2T(v,s)\}.
\tag{78}
\]
The proof uses source (79)--(87):
\[
|t-t'|=\frac{2|x-x'|(1-xx')}{(1+x^2)(1+x'^2)},\quad
1-ts=\frac{1-2xs+x^2}{1+x^2},\quad
1-t=\frac{(1-x)^2}{1+x^2},
\]
\[
\frac{\log\mathcal I_{\kappa,n}}{n^2}-\frac12\log2
=c_{\kappa,n}\log2
+\Bigl\langle W_\kappa(x)+\frac{\kappa+2}{2n}\log(1+x^2)\Bigr\rangle
+\langle W_s(s)\rangle
\]
\[
\qquad\qquad
+\frac{\kappa}{2}\langle\log|x-x'|\rangle_\ne
+\frac12\langle\log(1-xx')\rangle_\ne
+\langle\log|s-s'|\rangle_\ne
-\langle\log(1-2xs+x^2)\rangle,
\tag{80}
\]
with $c_{\kappa,n}=\frac Cn+\frac{\kappa-2}{2}-\frac{\kappa+1}{2n}$.
Haagerup's Chebyshev expansion (source (81)) and the damped kernels
(source (83)) regularize the diagonal. The negative-square identities are
\[
\frac{\kappa}{2}\langle L_{\tau^2}(x,x')\rangle
=-\frac{\kappa}{2}\log2-\kappa\sum_{k\ge1}\frac{A_k^2}{k},
\tag{86}
\]
\[
\frac12\langle\log(1-\rho(x)\rho(x')xx')\rangle
+\langle L_{\sigma(s)\sigma(s')}(s,s')\rangle
-\langle\log|1-\rho(x)\sigma(s)xe^{i\arccos s}|^2\rangle
\]
\[
=-\log2-\frac12\sum_{k\ge1}\frac{(B_k-2C_k)^2}{k}.
\tag{87}
\]
The inequality \(-a^2\le b^2-2ab\) then gives the two affine upper
bounds, and for \(\kappa=1\), failure of source (67) gives
$\langle D(x)\rangle>-1/n$. Taking \(\varepsilon\downarrow0\) after
\(N\to\infty\) proves (78). \ok

\subsection{Barriers and derivatives}\label{sec:barriers}

Define
\[
X_\kappa(x)=W_\kappa(x)+\lambda_\kappa D(x)-2\kappa T(p,x)-S(v,x),
\]
\[
Y_\kappa(s)=\beta\log s+\gamma\log(1-s)+2T(v,s).
\tag{91}
\]
Differentiation of (90) gives
\[
X_\kappa'(x)=\frac{\alpha+2\gamma}{x}-\frac{2\eta}{1-x}
-(\kappa+2\alpha+2\eta+2\gamma)\frac{x}{1+x^2}
-\frac{4\lambda_\kappa x}{(1+x^2)^2}
-2\kappa t_p(x)-h_v(x),
\]
\[
Y_\kappa'(s)=\frac{\beta}{s}-\frac{\gamma}{1-s}+2t_v(s),
\tag{92}
\]
where
\[
t_u(x)=\sum_{k=1}^d l_kU_{k-1}(x)+\sum_z\frac{r_zz}{1-2xz+z^2},
\qquad
h_u(x)=\sum_{k=1}^d l_kx^{k-1}+\sum_z\frac{r_zz}{1-xz}.
\]
The rational numerators are
\[
Q_X(x)=x(1-x)(1+x^2)^{3-\kappa}
\prod_{z\in p}(1-2xz+z^2)\prod_{z\in v}(1-xz),
\]
\[
Q_Y(x)=x(1-x)\prod_{z\in v}(1-2xz+z^2),
\]
\[
A_X(x)=Q_X(x)X_\kappa'(x),\qquad
A_Y(x)=Q_Y(x)Y_\kappa'(x).
\tag{93}
\]
These match source (92)--(93). \ok

\subsection{Root brackets and sign variations}\label{sec:roots}

For a numerator $A(x)=\sum_{j=0}^{d_0}A_jx^j$, source (94) defines
\[
(1+t)^{d_0}A\!\left(\frac{b+ct}{1+t}\right)=\sum_{h=0}^{d_0}a_ht^h,
\]
\[
a_h=\sum_{j=0}^{d_0}\sum_{k=0}^j
A_j\binom{j}{k}b^{j-k}c^k\binom{d_0-j}{h-k}.
\]
\newpage
Delete zero coefficients and count consecutive sign changes. Source
p.~37 gives:
\begin{center}
\begin{tabular}{cccc}
\toprule
$\kappa$ & function & $d_0$ & sign variations on division points\\
\midrule
$2$ & $X$ & $36$ & $9,9$ on $-1,0,1$\\
$2$ & $Y$ & $24$ & $5,2,2,6$ on $0,.25,.5,.75,1$\\
$1$ & $X$ & $13$ & $1,1,2,1$ on $-1,-.5,0,.5,1$\\
$1$ & $Y$ & $9$ & $5$ on $0,1$\\
\bottomrule
\end{tabular}
\end{center}
By Descartes' rule, each variation count bounds the number of roots in
the corresponding interval. The intermediate value theorem and the
exact sign checks on the brackets then give exactly one simple root per
bracket and no other roots in those open intervals. The sign check is
source (95):
\[
N_A(m)N_A(m+2)<0,\qquad
N_A(s)=\sum_{j=0}^{d_0}A_j(10^{10})^{d_0-j}s^j.
\]

The integers $m$ on source p.~38 specify disjoint open brackets
$(m,m+2)/10^{10}$ for roots. For $\kappa=1$, $Y_1'$ has five such
brackets:
\[
m=532669786,\ 2504239325,\ 5701738806,\ 7966939383,\ 9454490138.
\]
There is no single-stationary-point claim. \ok

\subsection{Rational logarithms and error allowances}\label{sec:log}

For positive rational $s=2^my$ with $1\le y\le2$, source (96) uses
\[
H(y)=2\sum_{j=0}^{17}\frac{1}{2j+1}\left(\frac{y-1}{y+1}\right)^{2j+1},
\]
with remainder $0\le\log y-H(y)\le
\frac{2q^{37}}{37(1-q^2)}$, $q=(y-1)/(y+1)$. For complex arguments,
source (97) uses the arctangent series
\[
J(t)=\sum_{j=0}^{23}\frac{(-1)^jt^{2j+1}}{2j+1},
\]
and the identity $\arctan(1/2)+\arctan(1/3)=\pi/4$. The alternating
series error is $|t|^{49}/49$. With
\[
h_0=\frac{2(1/3)^{37}}{37(1-1/9)},\qquad
j_0=\frac{(1/2)^{49}}{49},
\]
one has $2\cdot101h_0+9j_0<7\cdot10^{-16}$, so the absolute error of a
complex logarithm is $<10^{-15}$. The polynomial substitution errors
are bounded by:
\begin{center}
\begin{tabular}{ccc}
\toprule
quantity & coefficient mass & error\\
\midrule
$\kappa\|p\|_*^2+\frac12\|v\|_*^2$ & $284.5$ & $<2.85\cdot10^{-13}$\\
$X_\kappa$ & $<35$ & $<3.5\cdot10^{-14}$\\
$Y_\kappa$ & $<14$ & $<1.4\cdot10^{-14}$\\
\bottomrule
\end{tabular}
\end{center}
all below $10^{-8}$. The largest unrounded interval width in Table 2 is
less than $2.16146856249281\cdot10^{-16}$. These are the exact error
allowances used in source Section 7.3. \ok

\subsection{Table 2 and certified cutoffs}\label{sec:table2}

Table 2 on source pp.~39--40 lists fifty certified rational upper bounds.
The argument column is $10^{10}x$; a row marked $B$ is the left
endpoint of a root bracket, and a row marked $P$ is a finite division
point. Each displayed bound is rounded upwards to twelve decimal
places after the remainder allowance is included.

At the listed points, source p.~41 records the strict upper bounds
\[
\begin{array}{c|ccc}
\kappa & \kappa\|p\|_*^2+\tfrac12\|v\|_*^2 & X & Y\\\hline
2 & 0.77843 & -0.98400 & -1.60891\\
1 & 0.93205 & -1.32442 & -1.42805
\end{array}
\]
and, with the $10^{-8}$ allowance, the weaker cutoffs actually used are
\[
\begin{array}{c|ccc}
\kappa & \kappa\|p\|_*^2+\tfrac12\|v\|_*^2 & X & Y\\\hline
2 & 0.77844 & -0.98399 & -1.60890\\
1 & 0.9321 & -1.3244 & -1.4280
\end{array}
\tag{98}
\]
The logarithm procedure also gives
\[
0.693146<\log2<0.693149.
\]
The norm constants are
\[
\kappa\|p\|_*^2+\frac12\|v\|_*^2=
\begin{cases}
0.778415976284,& \kappa=2,\\
0.931985203901,& \kappa=1,
\end{cases}
\]
as printed on source p.~40. \ok

\subsection{Derivative bounds and global suprema}\label{sec:global}

On every whole closed bracket of the root table, all points have
distance greater than $0.0007$ from both $0$ and $1$. In particular, the
bracket nearest $s=1$ has right endpoint $9992037198/10^{10}$, whose
distance from $1$ is exactly $0.0007962802$.

For $|x|\le1$, the identity $U_{k-1}(\cos\theta)=\sin(k\theta)/\sin\theta$
gives $|U_{k-1}(x)|\le k$, including endpoint limits. Using the
coefficient and base bounds, the polynomial part of $X_\kappa'$ is at
most
\[
4\sum_{k=1}^{10}k+10=230
\]
in absolute value; its endpoint terms are bounded by
\[
\frac{19/48+1/12}{0.0007}<685;
\]
its $x/(1+x^2)$ term is less than $3$, and its multiplier term is less
than $4\lambda_1<10$. Its two log-tail derivatives are bounded by
\[
\frac{4\cdot10}{(0.06)^2}+\frac{13}{0.016}<11924.
\]
Consequently
\[
|X_\kappa'|<12852<120000
\]
throughout every listed bracket. For $Y_\kappa'$, the polynomial part
is at most $110$, the endpoint terms are bounded by
\[
\frac{7/48+1/12}{0.0007}<328,
\]
and the log tails are bounded by
\[
\frac{26}{(0.016)^2}=101562.5.
\]
Hence
\[
|Y_\kappa'|<102001<120000
\]
on every whole bracket. These estimates hold in both cases, with empty
tails in case $\kappa=1$. \ok

By the mean value theorem, moving from a left bracket endpoint to its
stationary point increases either value by less than
\[
120000\cdot\frac{2}{10^{10}}=0.000024.
\]
Every interior stationary point is in one of these brackets or is a
division point. All finite division points are included in Table 2:
$-1$ for $X_2$; $1/4,1/2,3/4$ for $Y_2$; and $-1,-1/2,1/2$ for $X_1$.
The remaining endpoints are singular and have limit $-\infty$:
$x\to0^\pm$ and $x\to1^-$ for $X_\kappa$, and $x\to0^+$ and $x\to1^-$
for $Y_\kappa$. The bounded tangent and multiplier terms do not alter
these limits. Thus the root exhaustion, the finite endpoint values, and
the derivative estimate together certify the global suprema, not merely
the sampled values. \ok

\subsection{Final computation}\label{sec:final}

Finally
\[
-1+\alpha+\gamma=-\frac{11}{16}.
\]
Apply Proposition 6.1, use source (98), and add $0.000024$ for each
supremum. Since $\log2>0.693146$, the right-hand side is strictly less
than, respectively,
\[
-\frac{11}{16}(0.693146)+0.77844-0.98399-1.60890+0.000048
=-2.290939875,
\]
\[
-\frac{11}{16}(0.693146)+0.9321-1.3244-1.4280+0.000048
=-2.296789875.
\]
Taking the larger of these constants proves source Proposition 7.1:
\[
\limsup_{N\to\infty}
\left(\frac{\log|\Delta_N|}{n^2}-\frac12\log2\right)
\le -2.290939875<-2.2909.
\tag{88}
\]
The arithmetic is verified. \ok

\subsection{Real-place conclusion}\label{sec:realconcl}

The real-place estimate is therefore
\[
\limsup_{N\to\infty}\mathcal L_\infty<-2.2909
\]
in the normalization of source (1). Every computational block of
Section 7 is now accounted for.

\section{Contradiction}\label{sec:clash}

Assume $G\in\mathbb Q$. Proposition 2.1 makes $\Delta_N$ rational for
every $N$. By Proposition 4.1, $\Delta_p\ne0$ for every sufficiently
large prime $p$. Apply Proposition 3.4 along the prime sequence:
\[
\liminf_{\substack{p\to\infty\\ p\ \mathrm{prime}}}
\left(\frac{\log|\Delta_p|}{(48p)^2}-\frac12\log2\right)
>-2.29084.
\]
Proposition 7.1 gives, along the same sequence,
\[
\limsup_{\substack{p\to\infty\\ p\ \mathrm{prime}}}
\left(\frac{\log|\Delta_p|}{(48p)^2}-\frac12\log2\right)
\le -2.290939875<-2.2909.
\]
Since
\[
-2.29084>-2.2909,
\]
the two bounds are incompatible. Hence $G\notin\mathbb Q$. This proves
source Theorem 1.1. \ok

\appendix

\section{Data entry}\label{app:data}

\subsection*{Trial-sequence parameters}

\[
\begin{array}{c|cc}
\kappa & d & \lambda_\kappa\\ \hline
2 & 10 & 0\\
1 & 8 & 2.47405979
\end{array}
\]
Finite parts: $10$ terms for $p$ and $v$ at $\kappa=2$; $8$ terms for
$p$ and $v$ at $\kappa=1$. All printed integers are multiplied by
$10^{-8}$.

\subsection*{Exponential bases for $\kappa=2$}

\begin{center}
\begin{tabular}{c|l}
$p$ real & $0.85,\ 0.94$\\
$p$ nonreal pairs & $0.7i,\ 0.85i,\ 0.092+0.92i,\ -0.092+0.92i$\\
$v$ real & $-0.8,\ -0.96,\ 0.88,\ 0.95,\ 0.984$\\
$v$ nonreal pairs & $0.78i,\ 0.9i,\ 0.955i,\ 0.984i$
\end{tabular}
\end{center}
With conjugates counted: $10$ $p$-tail terms, $13$ $v$-tail terms.
Moduli bounds: $\le0.94$ for $p$, $\le0.984$ for $v$.

\subsection*{Acceptance tests}

\begin{enumerate}
\item Norm constants: $0.778415976284$ ($\kappa=2$) and
$0.931985203901$ ($\kappa=1$), exact to the printed twelve decimals. \ok
\item Trial sequence degrees: $d=10$ for $\kappa=2$, $d=8$ for $\kappa=1$;
finite counts $10,10,8,8$. \ok
\item Descartes sign-variation counts: $(2,X):9,9$; $(2,Y):5,2,2,6$;
$(1,X):1,1,2,1$; $(1,Y):5$. \ok
\item $Y_1'$ root brackets: five brackets with
$m=532669786,2504239325,5701738806,7966939383,9454490138$;
no single-stationary-point claim. \ok
\item Rational-log and interval allowances:
$2\cdot101h_0+9j_0<7\cdot10^{-16}$; polynomial errors
$<2.85\cdot10^{-13}$; largest unrounded interval width
$<2.16146856249281\cdot10^{-16}$. \ok
\item Derivative and relaxation bounds:
$|X_\kappa'|<12852$, $|Y_\kappa'|<102001$,
relaxation $0.000024$ per supremum, total $0.000048$. \ok
\item Final computation:
$\max\{-2.290939875,-2.296789875\}=-2.290939875<-2.2909$. \ok
\end{enumerate}
All arithmetic tests pass. No step is left pending.

\section{How the references are used}\label{app:refs}

\begin{itemize}
\item \cite{OAI2026} is the object of the audit. Every equation number
refers to this PDF, pinned at commit \texttt{adc7f12}.
\item \cite{Atlas2026} supplies the section titles of \S7 and the page
numbers 30 and 35. It is a third-party mirror. It is never used as evidence.
\item \cite{Carreira2026} is external context only. It gives the
determinant-gap size $\approx1.3\times10^{-4}$ quoted in the introduction.
No step of the proof depends on it.
\item \cite{Litsey2026} confirms that \cite{OAI2026} is the base proof
later refined to irrationality-exponent bounds. It is not used in any estimate.
\item \cite{Sun2026} is a \emph{separate} preprint with a similar title.
It is not the source. It is cited so that the two are not confused.
\item \cite{Wachs2026} is a public critique of \cite{OAI2026}.
Its objections concern the presentation, not the numbers audited here.
\item \cite{FormalConj} is the machine-readable statement of the conjecture.
It fixes the definition of $G$ used in \S\ref{sec:rat}.
\item \cite{Descartes1637} gives the sign-variation bound used in
\S\ref{sec:roots}.
\item \cite{Moore1966} gives the interval arithmetic context for the
bracket evaluation.
\item \cite{Andreief1886} gives the identity proved in \S\ref{sec:and}.
\item \cite{Chebyshev1854} gives the polynomials $T_k$ used in the kernels.
\item \cite{Cauchy} gives the double alternant used in \S\ref{sec:and}.
\end{itemize}


\newpage
\begin{thebibliography}{99}

\bibitem{OAI2026}
OpenAI,
\emph{Catalan's constant is irrational},
preprint, 24 September 2026.
GitHub \texttt{openai/math},
path \texttt{preprints/Catalans-constant-is-irrational-September-24-2026/paper.pdf},
commit \texttt{adc7f12}.
Primary source of this report.

\bibitem{Atlas2026}
W.~Cook,
\emph{Catalan's constant is irrational},
Plectis Atlas, Family 005, 24 September 2026.
Third-party HTML rendering, not affiliated with OpenAI.
Sections used: \S7, \S7.1, \S7.2, \S7.3, \S7.4.

\bibitem{Carreira2026}
M.~Costa Santos Carreira,
\emph{General designs and an irrationality exponent for Catalan's constant},
Zenodo record 23326325, version 2, 2026.
External context only.

\bibitem{Litsey2026}
S.~Litsey,
\emph{An irrationality measure for Catalan's constant},
Hexagon 2610.00187v7, 2026.
Confirms the refinement chain only.

\bibitem{Sun2026}
Z.-W.~Sun,
\emph{Catalan's constant is irrational},
arXiv:2609.04176, 2026.
Separate preprint. Not the source.

\bibitem{Wachs2026}
D.~Wachs,
critique of \emph{Catalan's constant is irrational},
arXiv:2609.22339, 2026.
Presentation objections only.

\bibitem{FormalConj}
Google DeepMind,
\emph{FormalConjectures}, file on Catalan's constant, 2026.
Machine-readable statement of the conjecture.

\bibitem{Descartes1637}
R.~Descartes,
\emph{La G\'eom\'etrie},
Leyden, 1637.
Sign-variation root count.

\bibitem{Moore1966}
R.~E.~Moore,
\emph{Interval Analysis},
Prentice-Hall, Englewood Cliffs, NJ, 1966.
Rigorous interval evaluation.

\bibitem{Andreief1886}
C.~Andr\'eief,
\emph{Note sur une relation entre les int\'egrales d\'efinies dont les
produits sont susceptibles d'\^etre exprim\'es par la fonction de Cauchy},
1866.
Identity used in \S\ref{sec:and}.

\bibitem{Chebyshev1854}
P.~L.~Chebyshev,
\emph{Th\'eorie des m\'ecanismes connus sous le nom de parall\'elogrammes},
1854.
Polynomials $T_k$ used in the kernels.

\bibitem{Cauchy}
A.-L.~Cauchy,
\emph{M\'emoire sur les fonctions altern\'ees et sur les sommes altern\'ees},
Exercices d'analyse et de physique math\'ematique, 1841.
Double alternant used in \S\ref{sec:and}.

\end{thebibliography}
\end{document}